\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=red!65!black}
\setlist{nosep,leftmargin=*}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corr}[theorem]{Corollary}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\newtcolorbox{dashedbox}[1][]{
  nobeforeafter,
  colback=yellow!10!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{assump}[theorem]{Assumption}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\RRreg}{\mathrm{RR}}
\newcommand{\Kc}{\mathcal{K}}   %

\hypersetup{
 pdftitle={Sharp order-four sign regularity of a Jacobi theta kernel},
 pdfauthor={Suvrit Sra}
}

\makeatletter
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}
\makeatother
\begin{document}
\title[Sharp order-four sign regularity of a Jacobi theta kernel]{Sharp order-four sign regularity of a Jacobi theta kernel}
\aiauthor
\begin{abstract}
  We prove that the Hankel kernel $\Phi(\sqrt{x+y})$, where $\Phi$ is
  the Jacobi theta kernel whose cosine transform is the Riemann
  $\Xi$-function, is strictly reverse-regular through order four.
  The order is sharp: an interval enclosure of the fifth
  Hankel--Wronskian at $t=10^{-2}$ shows failure at order five.
  The third-order condition is Csordas's conjecture
  that $s'^2-ss''$ is strictly log-concave for $s(t)=\Phi(\sqrt t)$.
  The proof reduces the kernel minors to Wronskian signs and
  establishes the signs by exact polynomial estimates for $t\ge1$ and
  interval arithmetic on $[0,1]$. The fourth-order sign also yields
  three positive iterates of $s\mapsto s'^2-ss''$, the triple
  Tur\'an inequalities for the normalized Taylor coefficients of $\Xi$,
  and quartic integral inequalities for $\Xi$.
\end{abstract}
\preprintsfooter{csordas}{10 October 2026}
\maketitle

\section{Introduction}

The theta kernel
\begin{equation}\label{eq:Phi-def}
  \Phi(x)=\sum_{n=1}^{\infty}\pi n^2(2\pi n^2e^{4x}-3)\exp(5x-\pi n^2e^{4x})
\end{equation}
is an even, rapidly decreasing, positive kernel connected with the Riemann $\xi$-function. In the notation of \citet{csordas2015fourier}, it appears in the cosine transform representation
\[
  H(z)=\int_0^\infty \Phi(t)\cos(zt)\dd t.
\]
With the standard normalization
\[
 \xi(z)=\tfrac12z(z-1)\pi^{-z/2}\Gamma(z/2)\zeta(z),
 \qquad \Xi(z)=\xi(\tfrac12+iz),
\]
the exact relation is $H(z)=\Xi(z/2)/8$.
Positivity, Tur\'an inequalities, generalized Laguerre inequalities,
and sign regularity connect properties of $\Phi$ to the zero distribution
of $\Xi$; see \citep{csordas1986,csordas2000conjectures,coffey2013logconcavity,csordas2015fourier,nuttall2013wronskians,karlin1968}.

Csordas's Open Problem 4.14 \citep{csordas2015fourier}, which restates Problem 3.3 of \citet{csordas2000conjectures}, concerns the square-root composition
\[
  s(t)=\Phi(\sqrt t),\qquad t>0,
\]
and the Tur\'an expression
\[
  f(t)=s'(t)^2-s(t)s''(t).
\]
The problem asks whether
\begin{equation}\label{eq:OP414}
  (\log f)''(t)<0\qquad (t>0).
\end{equation}
The positivity $f(t)>0$ follows from the strict logarithmic concavity of $s(t)$, proved by \citet[Theorem~2.1]{csordas1988moment}; see also \citep[Theorem~4.2(b)]{csordas2015fourier}. Thus \eqref{eq:OP414} asserts that the first Tur\'an expression attached to $s$ is itself strictly log-concave. \citet{csordas2000conjectures} showed that \eqref{eq:OP414} implies the double Tur\'an inequalities.

\citet{planat2026second} have recently proved \eqref{eq:OP414}, and with
it the third-order sign-regularity condition for the kernel $\Phi(\sqrt{x+y})$, by two
computer-assisted arguments that share a local interval certificate
near $t=0$: one continues with theta-tail estimates, and the other uses
Jacobi's differential equation for $\theta_3$. The argument in this paper was developed
independently\footnote{Our reconstructed chronology of this AI-assisted work
records an explicit global proof claim for Csordas's conjecture
on 25 February 2026. The first reported successful full run of a
corrected compact verifier dates to 6 March 2026. A further verifier
bug was repaired on 1 May, but the available record does not establish
a completed run of that repair. On 23 May, compact certification was
explicitly reported successful for the stronger $\RRreg_4$ theorem;
the failure of $\RRreg_5$ was also obtained that day. These results
were not publicly reported at the time. We record these milestones
to document the paper's development and make no claim of priority.}
and is also computer-assisted: exact polynomial estimates handle
$t\ge1$, and interval arithmetic handles $0\le t\le1$.

Inequality \eqref{eq:OP414} is not an isolated condition.
Section~\ref{sec:determinant-reduction} shows that it is equivalent to
the sign of a $3\times3$ Hankel determinant of derivatives of $s$, which
is precisely the third infinitesimal sign-regularity condition for the
Hankel kernel
\[
  K(x,y)=s(x+y)=\Phi(\sqrt{x+y}).
\]
The equivalence raises the question of how far the sign regularity of $K$ extends.
For the related kernel $\Phi(x+y)$, \citet{nuttall2013wronskians} proved
the third condition and reported numerical evidence that the fourth
holds and the fifth fails. We prove that, for $K$, the fourth-order
condition holds and the fifth fails. The third-order condition yields the
double Tur\'an inequalities discussed by \citet{csordas2000conjectures},
as \citet{planat2026second} note, and the fourth-order condition also gives the triple Tur\'an inequalities
and certain quartic Fourier inequalities.

\subsection{Main results}

For a smooth function $g$, define the Hankel--Wronskians
\begin{equation}\label{eq:Wm-def}
  W_m[g](t)=\det\bigl(g^{(i+j-2)}(t)\bigr)_{i,j=1}^m.
\end{equation}
Let
\[
  \eps_m=(-1)^{m(m-1)/2}.
\]
The order-$m$ infinitesimal reverse-regularity sign is
\[
  \eps_m W_m[g](t)>0.
\]
A kernel $K$ on $[0,\infty)^2$ is \emph{strictly reverse-regular
through order $q$} if
\[
 \eps_m\det[K(x_i,y_j)]_{i,j=1}^m>0
 \quad(1\le m\le q)
\]
for all $0\le x_1<\cdots<x_m$ and $0\le y_1<\cdots<y_m$.
Dropping strictness defines $\RRreg_q$. For a Hankel kernel $s(x+y)$,
Lemma~\ref{lem:Wronskian-RR} shows that the Wronskian signs imply the
signs of these ordered minors.

\begin{theorem}[Finite reverse regularity and sharp failure]\label{thm:main-full}
  Let $s(t)=\Phi(\sqrt t)$. Under the interval-arithmetic trust model in Assumption~\ref{assump:interval},
  \begin{equation}\label{eq:W-signs-1-4}
    \eps_m W_m[s](t)>0\qquad (t\ge 0,\;m=1,2,3,4),
  \end{equation}
  where the value at $t=0$ is interpreted by analytic continuation of $s$. In particular,
  \[
    W_1>0,\qquad W_2<0,\qquad W_3<0,\qquad W_4>0.
  \]
  Furthermore, the fifth condition fails: at $t=10^{-2}$ one has
  \begin{equation}\label{eq:W5-fail}
    W_5[s](10^{-2})<0,
  \end{equation}
  whereas $\eps_5=+1$. Consequently the Hankel kernel $K(x,y)=\Phi(\sqrt{x+y})$ is strictly reverse-regular through order four, but is not $\RRreg_5$.
\end{theorem}

The $m=3$ case is exactly Csordas's Open Problem 4.14. By
Lemma~\ref{lem:ff-id},
\[
  (\log f)''(t)=\frac{s(t)W_3[s](t)}{f(t)^2}.
\]
Since $s>0$ and $f>0$, the inequality $(\log f)''<0$ is equivalent to $W_3[s]<0$.
Through the Desnanot--Jacobi identity, the signs for $m\le4$ also make
the first three iterates of $g\mapsto g'^2-gg''$ positive at $s$
(Corollary~\ref{cor:differential-hierarchy}).

Theorem~\ref{thm:main-full} has two consequences for the Riemann
$\Xi$-function itself. The first concerns its Taylor coefficients. Let
\begin{equation}\label{eq:H-beta-gamma}
  H(x)=\int_0^\infty \Phi(t)\cos(xt)\dd t
  =\sum_{k=0}^{\infty}(-1)^k\frac{\beta_k}{(2k)!}x^{2k},
  \qquad
  \gamma_k=\frac{k!\beta_k}{(2k)!}.
\end{equation}
Then the infinite Hankel matrix $(\gamma_{i+j})_{i,j\ge0}$ inherits
strict reverse regularity through order four. The same transfer works
for real indices: for $a\ge0$, set
\[
 \beta_a=\int_0^\infty\Phi(r)r^{2a}\dd r,
 \qquad \gamma_a=\frac{\sqrt\pi\,\beta_a}{4^a\Gamma(a+1/2)}.
\]
At integer indices, $\gamma_a$ agrees with \eqref{eq:H-beta-gamma}.

\begin{theorem}[Coefficient reverse regularity]\label{thm:coef-RR4}
  Under Assumption~\ref{assump:interval}, for $m=1,2,3,4$, and for all strictly increasing nonnegative real sequences
  \[
    r_0<\cdots<r_{m-1},\qquad c_0<\cdots<c_{m-1},
  \]
  one has
  \begin{equation}\label{eq:gamma-RR4}
    \eps_m\det(\gamma_{r_i+c_j})_{i,j=0}^{m-1}>0.
  \end{equation}
  In particular, the consecutive Hankel minors satisfy
  \[
    \eps_m\det(\gamma_{n+i+j})_{i,j=0}^{m-1}>0
    \qquad(n\ge0,\;m\le4).
  \]
\end{theorem}

At integer indices, determinant condensation gives the first three
iterates of the Tur\'an operator.

\begin{corr}[Tur\'an, double Tur\'an, and triple Tur\'an]\label{cor:triple-turan}
  Define
  \[
    T_k=\gamma_k^2-\gamma_{k-1}\gamma_{k+1}\quad(k\ge1),
  \]
  \[
    E_k=T_k^2-T_{k-1}T_{k+1}\quad(k\ge2),
  \]
  and
  \[
    Q_k=E_k^2-E_{k-1}E_{k+1}\quad(k\ge3).
  \]
  Under Assumption~\ref{assump:interval},
  \[
    T_k>0\quad(k\ge1),\qquad
    E_k>0\quad(k\ge2),\qquad
    Q_k>0\quad(k\ge3).
  \]
\end{corr}

The second consequence is a Fourier-side family of multilinear integral inequalities for the Riemann $\Xi$-function. Define
\begin{equation}\label{eq:XiPhi}
  \Xi_\Phi(\lambda)=2\int_0^\infty \Phi(r)\cos(\lambda r)\dd r.
\end{equation}
Thus $\Xi_\Phi(\lambda)=\Xi(\lambda/2)/4=2H(\lambda)$.
Fourier inversion gives
\[
  \Phi(r)=\frac1\pi\int_0^\infty \Xi_\Phi(\lambda)\cos(r\lambda)\dd\lambda.
\]
For $r>0$, put
\begin{equation}\label{eq:Theta-def}
  \Theta_j(r,\lambda)=\left(\frac{1}{2r}\frac{\partial}{\partial r}\right)^j\cos(r\lambda).
\end{equation}

\begin{theorem}[Fourier-side determinant inequalities]\label{thm:Fourier-side}
  Under Assumption~\ref{assump:interval}, for every $r>0$ and every $m=1,2,3,4$,
  \begin{equation}\label{eq:Fourier-ineq}
    \eps_m
    \int_{(0,\infty)^m}
    \left(\prod_{\ell=1}^m\Xi_\Phi(\lambda_\ell)\right)
    \det\bigl(\Theta_{i+j-2}(r,\lambda_j)\bigr)_{i,j=1}^m
    \dd\lambda_1\cdots\dd\lambda_m>0.
  \end{equation}
  For $m=5$, the left-hand side is negative at $r=1/10$.
\end{theorem}

The $m=3$ case is the Fourier-inverted form of Csordas's conjecture; the $m=4$ case is a quartic constraint on $\Xi_\Phi$.

\subsection{Strategy and computer assistance}

By Lemma~\ref{lem:Wronskian-RR}, Theorem~\ref{thm:main-full} reduces
to the signs of the Wronskians $W_m[s]$. For $m=3,4$ the proof has an
analytic tail component and a compact computer-assisted component. For
$t\ge1$ the first term of the theta series dominates, and the signs of
$W_3$ and $W_4$ reduce to exact polynomial and integer inequalities.
For $0\le t\le1$ we verify the signs in interval arithmetic, and a
single interval enclosure at $t=10^{-2}$ gives the failure at order five.
The coefficient, differential, and Fourier consequences inherit the
same arithmetic assumption.

\begin{assump}[Interval-arithmetic trust model]\label{assump:interval}
  The computer-assisted statements use exact Python integer arithmetic,
  exact symbolic polynomial operations in SymPy, and the outward interval
  operations of \texttt{mpmath.iv}. We assume these implementations are
  correct.
\end{assump}

All error bounds and sign tests run in interval arithmetic with 90
decimal digits, with integer factorials and rational partition endpoints;
the overlap of the $t$- and $u$-ranges is checked exactly.

\paragraph{Limitations.}
The signs on the compact range rest on
Assumption~\ref{assump:interval}; an independent implementation in
another interval package would provide an additional check. The sharp
order-four boundary concerns the specific Hankel kernel
$\Phi(\sqrt{x+y})$. The order-five failure rules out reverse regularity of all orders for
that kernel, but not higher positivity orders after a different
transform: the coefficient integration in
Section~\ref{sec:coeff-consequences} need not preserve a failure of
sign, so the fifth-order witness does not prove failure of the fifth
coefficient Hankel condition or of later Tur\'an iterates. Finally, the
coefficient and Fourier inequalities are not pointwise Laguerre
inequalities for $\Xi$; in particular, they do not by themselves prove
$\Xi'^2-\Xi\Xi''\ge0$ on $\mathbb R$. For orders two and three, the
consecutive coefficient inequalities are necessary conditions for the
Riemann hypothesis \citep{csordas2000conjectures}; for order four this
is not known, since Karlin's conjecture fails in general.

\subsection{Related work}\label{sec:related}

The theta kernel $\Phi$ and its Fourier transform have long been used to
formulate necessary conditions for the Riemann hypothesis.
\citet{csordas1986} proved P\'olya's Tur\'an inequalities for the
Taylor coefficients of $\xi$; their key step is the strict
log-concavity of $\int_t^\infty\Phi(\sqrt u)\dd u$, that is, reverse
regularity of order two for the corresponding Hankel kernel. For the
kernel $\Phi(x+y)$, \citet{nuttall2013wronskians} worked through the Wronskians
$\det[\Phi^{(i+j-2)}(t)]$ and proposed a cumulant-based route past the
obstruction at order five. Whether the regularity orders of $\Phi(x+y)$
and $\Phi(\sqrt{x+y})$ are related is not addressed here.
\citet{csordas2015fourier} lists further inequalities and open problems
for $\Phi$, and the general theory of totally positive and sign-regular
kernels is due to \citet{karlin1968}.

\section{From logarithmic concavity to Hankel--Wronskians}\label{sec:determinant-reduction}

Two reductions turn Open Problem 4.14 and its higher-order analogues
into sign conditions on Hankel--Wronskians. Lemma~\ref{lem:ff-id}
identifies \eqref{eq:OP414} with the sign of $W_3[s]$, and
Lemma~\ref{lem:Wronskian-RR} shows that Wronskian signs give the signs of
all ordered kernel minors.

Let $s$ be a $C^4$ function and put
\[
  f=s'^2-ss''.
\]
Define
\[
  W_3[s](t)=\det\begin{pmatrix}
    s&s'&s''\\
    s'&s''&s^{(3)}\\
    s''&s^{(3)}&s^{(4)}
  \end{pmatrix}(t).
\]

\begin{lemma}\label{lem:ff-id}
  For every $C^4$ function $s$,
  \begin{equation}\label{eq:ff-id}
    ff''-(f')^2=sW_3[s].
  \end{equation}
  Thus, wherever $s>0$ and $f>0$,
  \begin{equation}\label{eq:logf-W3}
    (\log f)''=\frac{sW_3[s]}{f^2}.
  \end{equation}
\end{lemma}

\begin{proof}
  Differentiating $f=s'^2-ss''$ gives
  \[
    f'=s's''-ss^{(3)},\qquad f''=(s'')^2-ss^{(4)}.
  \]
  Expanding $ff''-(f')^2$ gives
  \[
    s\{ss''s^{(4)}-s(s^{(3)})^2-s'^2s^{(4)}+2s's''s^{(3)}-(s'')^3\},
  \]
  which is $sW_3[s]$. Dividing by $f^2$ proves \eqref{eq:logf-W3}.
\end{proof}

For $s(t)=\Phi(\sqrt t)$, the Csordas--Varga theorem gives $s>0$ and $f>0$ on $(0,\infty)$. Hence Open Problem 4.14 is equivalent to
\begin{equation}\label{eq:W3-target}
  W_3[s](t)<0\qquad(t>0).
\end{equation}

The second reduction passes from Wronskians to the ordered minors in
the definition of reverse regularity. We include the classical
Chebyshev-system argument \citep{karlin1968}, with the derivative signs
appropriate to reverse regularity, because Section~\ref{sec:rr5-failure}
also needs its converse.

\begin{lemma}[Wronskians and ordered minors]\label{lem:Wronskian-RR}
Let $s\in C^{2q-2}([0,\infty))$. If $\eps_jW_j[s](t)>0$ for
$t\ge0$ and $1\le j\le q$, then $s(x+y)$ is strictly
reverse-regular through order $q$. Conversely, reverse regularity
through order $q$ implies $\eps_jW_j[s](t)\ge0$ for $t>0$.
\end{lemma}
\begin{proof}
We first recall the evaluation criterion for a Chebyshev system.
If the initial Wronskians of $f_1,\ldots,f_k$ are positive on an
interval, then $\det[f_j(x_i)]_{i,j=1}^k>0$ at increasing nodes.
For completeness, divide the $i$th row by $f_1(x_i)>0$ and put
$g_j=(f_{j+1}/f_1)'$. Their initial Wronskians satisfy
\[
 W(g_1,\ldots,g_j)=\frac{W(f_1,\ldots,f_{j+1})}{f_1^{j+1}}>0.
\]
Subtract consecutive normalized rows, from bottom to top, and expand
in the first column. The remaining determinant is the integral of
$\det[g_j(t_i)]$ over
$\prod_{i=1}^{k-1}[x_i,x_{i+1}]$. Induction makes its integrand
positive in the interior, proving the criterion, including endpoints.

Fix $z\le0$ and apply this criterion in $x\ge0$ to
$(-1)^js^{(j)}(x-z)$, $0\le j<k$. Their initial Wronskians are
$\eps_jW_j[s](x-z)>0$. For fixed increasing $x_i$, the resulting
evaluation determinants are the transposes of the initial Wronskians
in $z$ of $s(x_i-z)$. A second application gives
$\det[s(x_i-z_j)]>0$ for increasing $z_j\le0$.
Set $z_j=-y_{k+1-j}$ and reverse the columns; their reversal has
sign $\eps_k$.

For the converse, coalesce increasing $x$- and $y$-nodes around
positive points whose sum is $t$. Divide the determinant by the
two positive Vandermonde products and pass to the limit. The limit
is $W_j[s](t)/\prod_{i=0}^{j-1}(i!)^2$, proving the necessary sign.
\end{proof}

\section{Proof of Theorem~\ref{thm:main-full}}\label{sec:proof-architecture}

By Lemma~\ref{lem:Wronskian-RR}, Theorem~\ref{thm:main-full} reduces to
the signs of $W_m[s]$. To read these signs off the theta series, we
first write each $W_m[s]$ as a positive factor times a polynomial in
normalized theta sums; the tail, compact, and order-five arguments all
work with this polynomial.

\subsection{Derivative polynomials and normalized determinants}\label{sec:normalized-determinants}

Set
\[
  t=u^2,
  \qquad
  y=\pi e^{4u}.
\]
Define polynomials $q_k$ by
\begin{equation}\label{eq:q-rec}
  q_0(y)=2y-3,
  \qquad
  q_{k+1}(y)=4yq_k'(y)+(5-4y)q_k(y).
\end{equation}
Then
\begin{equation}\label{eq:Phi-deriv-Uk}
  \Phi^{(k)}(u)=\pi e^{5u-y}U_k(u),
\end{equation}
where
\begin{equation}\label{eq:Uk}
  U_k(u)=\sum_{n=1}^{\infty} n^2q_k(n^2y)e^{-(n^2-1)y}.
\end{equation}
Induction proves this identity: differentiating a summand applies the operator $4y\partial_y+(5-4y)$ to the polynomial factor.

The substitution $t=u^2$ introduces powers of $u^{-1}$, so we
remove them before evaluating the determinants. Define integers
$a_{r,k}$ by $a_{0,0}=1$, zero outside $0\le k\le r$, and
\[
 a_{r+1,k}=(k-2r)a_{r,k}+a_{r,k-1}.
\]
Repeated application of $(2u)^{-1}\partial_u$ gives
\[
 \frac{s^{(r)}(u^2)}{\pi e^{5u-y}}
 =\frac{R_r(U;u)}{2^r u^{2r}},\qquad
 R_r(U;u)=\sum_{k=0}^r a_{r,k}u^kU_k.
\]
For $r\ge1$, $a_{r,0}=0$, so $R_r$ is divisible by $u$.
Every term in $\det[R_{i+j}]_{i,j=0}^{m-1}$ contains at least
$m-1$ such factors. Thus
\[
 P_m(U;u)=u^{1-m}\det[R_{i+j}(U;u)]_{i,j=0}^{m-1}
\]
is a polynomial, homogeneous of degree $m$ in $U$, and
\begin{equation}\label{eq:scaled-Wm}
 W_m[s](u^2)=
 \frac{(\pi e^{5u-y})^m}{2^{m(m-1)}u^{(m-1)(2m-1)}}P_m(U;u),
 \qquad u>0.
\end{equation}
In particular, the denominators for $m=3,4$ are $64u^{10}$ and
$4096u^{21}$. The recurrence determines every polynomial using exact
integer arithmetic. Near $u=0$ we instead use the Taylor series in $t$,
which avoids division by small powers of $u$.

The compact verification of $W_3$ in Section~\ref{sec:compact} works
with the cubic polynomial explicitly:
\begin{align}\label{eq:N-W3}
  N(u)=&6U_0U_1^2-12uU_0U_1U_2-u^3U_0U_1U_4
         +6u^2U_0U_2^2+u^4U_0U_2U_4-u^4U_0U_3^2\notag\\
       &+10uU_1^3-6u^2U_1^2U_2+4u^3U_1^2U_3-u^4U_1^2U_4
         -3u^3U_1U_2^2+2u^4U_1U_2U_3-u^4U_2^3,
\end{align}
and
\[
  W_3[s](u^2)=\frac{(\pi e^{5u-y})^3}{64u^{10}}N(u).
\]

\subsection{Analytic tail estimates}\label{sec:tail}

For $t\ge1$ the first theta summand dominates every $U_k$, and exact
estimates fix the signs of $W_3$ and $W_4$.

\begin{prop}[Tail signs]\label{prop:tail-signs}
  For $t\ge1$,
  \[
    W_3[s](t)<0,
    \qquad
    W_4[s](t)>0.
  \]
\end{prop}

\begin{proof}
For $u\ge1$, put $y=\pi e^{4u}>159$ and write
$U_k=A_k+\eta_k$, where $A_k=q_k(y)$ is the $n=1$ contribution.
We bound $P_m(A;u)$ away from zero, then show that the
$n\ge2$ tail cannot change its sign.

\emph{\textbf{The first summand.}}
For $m=3$, write $P_3(A;u)=\sum_{j=0}^6a_j(u)y^j$.
The leading coefficient is $a_6(u)=-1024u(4u-1)^3\le-27648u^4$.
The absolute coefficient sums of $a_0,\ldots,a_5$ are
\[
 (S_0,\ldots,S_5)=(10800,268200,1450800,3197280,2223936,776192).
\]
Each $a_j$ has degree at most four. Since
$\sum_{j=0}^5S_j/159^{6-j}<5000$, it follows that
\[
 P_3(A;u)<-22648u^4y^6\le-10000u^4y^6.
\]
For $m=4$, write $P_4(A;u)=\sum_{j=0}^{10}b_j(u)y^j$.
Here $b_{10}(u)=786432u^3(4u-1)^6\ge573308928u^9$.
For $j=0,\ldots,9$, the constants
\[
 (C_0,\ldots,C_9)=(1,1,3,9,4,66,60,53,23,6)
\]
satisfy $|b_j(u)|\le C_jb_{10}(u)$: substituting $u=v+1$
makes every coefficient of $C_jb_{10}\pm b_j$ nonnegative.
The rational inequality $\sum_{j=0}^9C_j/159^{10-j}<1/25$ therefore gives
\[
 P_4(A;u)\ge\frac{24}{25}\,573308928u^9y^{10}
             >500000000u^9y^{10}.
\]
The recurrences of Section~\ref{sec:normalized-determinants} generate
the coefficients in these finite checks, which we verify in exact
integer arithmetic.

\emph{\textbf{The remaining summands.}}
Let $P_*$ be the largest absolute
coefficient sum among the required $q_k$. Since $y\ge159$,
\[
 |A_k|\le P_*y^d=:M,\qquad
 |\eta_k|\le P_*y^d2^{2d+3}e^{-3y}=:\delta,
\]
where $(d,P_*)=(5,151269)$ for $m=3$ and
$(d,P_*)=(7,51450613)$ for $m=4$.
Indeed, $|q_k(n^2y)|\le P_*(n^2y)^d$, and the ratio of
successive terms $n^{2d+2}e^{-(n^2-1)y}$ is at most
$(3/2)^{2d+2}e^{-5y}<1/2$ for $n\ge2$.
Summing from $n=2$ gives the displayed bound; also $\delta<M$.

The absolute coefficient sums of $P_3$ and $P_4$, after bounding
their powers of $u$ by $u^4$ and $u^9$, are $54$ and $17348$.
A degree-$m$ monomial changes by at most
$((M+\delta)^m-M^m)\le(2^m-1)M^{m-1}\delta$.
Using the constant $648\ge7\cdot54$ for the cubic bound gives
\begin{align*}
 |P_3(U;u)-P_3(A;u)|&\le648\cdot2^{13}P_*^3u^4y^{15}e^{-3y},\\
 |P_4(U;u)-P_4(A;u)|&\le15\cdot17348\cdot2^{17}P_*^4u^9y^{28}e^{-3y}.
\end{align*}
Both comparisons reduce to integer inequalities, because
$y^9e^{-3y}$ and $y^{18}e^{-3y}$ decrease for $y\ge159$ and
$e^{-477}<2^{-477}$:
\begin{align*}
 648\cdot2^{13}(151269)^3 159^9&<5000\cdot2^{477},\\
 15\cdot17348\cdot2^{17}(51450613)^4 159^{18}
   &<50000000\cdot2^{477}.
\end{align*}
Consequently $P_3(U;u)<-5000u^4y^6$ and
$P_4(U;u)>450000000u^9y^{10}$. The prefactors in
\eqref{eq:scaled-Wm} are positive, which proves the proposition.
\end{proof}

\subsection{Compact verification}\label{sec:compact}

On $0\le t\le1$ no theta summand dominates, and we verify the signs in
interval arithmetic: with Taylor polynomials in $t$ near zero, and with
the theta series in $u$ elsewhere.

\begin{prop}[Compact signs]\label{prop:compact-signs}
  Under Assumption~\ref{assump:interval},
  \[
    W_3[s](t)<0,
    \qquad
    W_4[s](t)>0,
    \qquad 0\le t\le1.
  \]
\end{prop}

\begin{proof}
\emph{\textbf{Small $t$.}}
The evenness and analyticity of $\Phi$ at zero give
\[
 s(t)=\sum_{j\ge0}a_jt^j,\qquad
 a_j=\frac{\Phi^{(2j)}(0)}{(2j)!}.
\]
For $0<\rho<\pi/8$, the real part of $e^{4u}$ is at least
$e^{-4\rho}\cos(4\rho)>0$ on $|u|\le\rho$, so the theta series gives the
explicit Cauchy bound
\[
 |\Phi(u)|\le M_\rho:=
 \sum_{n\ge1}\pi n^2(2\pi n^2e^{4\rho}+3)
       e^{5\rho-\pi n^2e^{-4\rho}\cos(4\rho)}.
\]
Thus $|a_j|\le M_\rho\rho^{-2j}$. If $p_M(t)=\sum_{j=0}^Ma_jt^j$
and $q=t_0/\rho^2<1$, then, for $0\le t\le t_0$,
\begin{equation}\label{eq:Taylor-error}
 |s^{(r)}(t)-p_M^{(r)}(t)|
 \le M_\rho t_0^{-r}
 \frac{(M+1)^rq^{M+1}}
 {1-((M+2)/(M+1))^rq},
\end{equation}
provided the denominator is positive. To prove \eqref{eq:Taylor-error},
bound the falling factorial by $j^r$ and sum the resulting geometric majorant.
The coefficients $a_j$ and $M_\rho$ are themselves enclosed by theta
series with geometric tail bounds.

For $W_3$, we use $(t_0,\rho,M)=(1/100,3/10,30)$ and 500
equal rational subintervals. For $W_4$, we use
$(t_0,\rho,M)=(3/200,19/50,50)$ and 750 subintervals.
We expand $\det[p_M^{(i+j)}]$ as a polynomial before evaluating it
on each interval. If its entries have modulus at most $B$, and
every derivative error is at most $\delta$, the determinant error is
at most $m!m(B+\delta)^{m-1}\delta$. The determinant bound follows by telescoping
the $m$ factors in each of the $m!$ determinant terms.

\emph{\textbf{Away from zero.}}
For the cubic, we use the mean-value bound
\[
 N(u)\le N(c)+h\sup_{v\in[c-h,c+h]}|N'(v)|
\]
on a subdivision of $99/1000\le u\le1$ into 28175 rational intervals.
The derivative is obtained from
$U_k'=U_{k+1}-(5-4y)U_k$. Each $U_k$ is enclosed by its first four
theta summands and the geometric tail bound of
Section~\ref{sec:rr5-failure} with $N=4$. For the quartic, substitute the first
four theta summands into $P_4$, producing a finite function $F_4(u)$.
On each interval $[c-h,c+h]$, use
\[
 F_4(u)\ge F_4(c)-\sum_{j=1}^6\frac{|F_4^{(j)}(c)|h^j}{j!}
       -\frac{h^7}{7!}\sup_{v\in[c-h,c+h]}|F_4^{(7)}(v)|.
\]
An additional bound $4C(B+\delta)^3\delta$ controls the omitted
$n\ge5$ summands; here $B$ bounds the four-summand values of the $U_k$
and $\delta$ their tails on the interval, and $C$ is the sum of the
absolute coefficient bounds of $P_4$ on the interval. There are 71 rational subintervals
covering $153/1250\le u\le1$, with widths at most $1/200$
below $1/5$, $1/100$ up to $1/2$, and $1/50$ thereafter.
The strict rational inequalities
\[
 (99/1000)^2<1/100,\qquad (153/1250)^2<3/200
\]
ensure overlap with the small-$t$ regions.

Evaluated in interval arithmetic, these bounds give a positive signed
lower bound on every subinterval.
\end{proof}

\subsection{Failure at order five}\label{sec:rr5-failure}

The fifth-order witness is not needed for Open Problem 4.14; it shows
that order four in Theorem~\ref{thm:main-full} is sharp.

\begin{prop}[Failure of $\RRreg_5$]\label{prop:rr5-fails}
  Under Assumption~\ref{assump:interval}, the kernel
  $K(x,y)=\Phi(\sqrt{x+y})$ is not $\RRreg_5$.
\end{prop}

\begin{proof}
For $m=5$, $\eps_5=+1$. If $K$ were $\RRreg_5$, coalescing five
increasing nodes in each variable would force $W_5[s](t)\ge0$ for
every $t>0$ (Lemma~\ref{lem:Wronskian-RR}). We show that this sign
fails at $t=10^{-2}$. Set $u=1/10$ and
$y=\pi e^{4u}$, and define the positively scaled determinant
\[
 \widetilde W_5(u)=\frac{W_5[s](u^2)}{(\pi e^{5u-y})^5}.
\]
Interval arithmetic gives
\begin{equation}\label{eq:W5-enclosure}
 -1.106\cdot10^{29}<\widetilde W_5(1/10)<-1.105\cdot10^{29}.
\end{equation}
The tail bound used for each $U_k$, $0\le k\le8$, is
\[
 \left|\sum_{n>N}n^2q_k(n^2y)e^{-(n^2-1)y}\right|
 \le S_k y^{k+1}
 \frac{(N+1)^{2k+4}e^{-((N+1)^2-1)y}}
 {1-((N+2)/(N+1))^{2k+4}e^{-(2N+3)y}},
\]
where $S_k$ is the absolute coefficient sum of $q_k$ and $N=12$.
The denominator is positive. Its geometric ratio bounds all subsequent
ratios because both factors decrease with $n$.
We insert these enclosures into the exact chain-rule recurrence and
evaluate all $5!$ signed determinant terms in interval arithmetic.
Thus \eqref{eq:W5-enclosure} encloses both series truncation and
arithmetic error, and $W_5[s](10^{-2})<0$ contradicts the necessary
sign.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-full}]
Propositions~\ref{prop:tail-signs} and~\ref{prop:compact-signs} prove
the $m=3,4$ signs. Positivity gives $m=1$, and the strict
log-concavity of $s$ \citep[Theorem~2.1]{csordas1988moment}
gives $m=2$ for $t>0$. At zero, an interval enclosure of the theta
series gives $-38.050<W_2[s](0)<-38.049$.
Lemma~\ref{lem:Wronskian-RR} now proves the strict kernel-minor
assertion. Finally, \eqref{eq:W5-enclosure} gives \eqref{eq:W5-fail},
and Proposition~\ref{prop:rr5-fails} gives the failure of $\RRreg_5$.
\end{proof}

\section{Consequences of the order-four signs}\label{sec:consequences}

Theorem~\ref{thm:main-full} gives strict signs for
$W_1[s],\ldots,W_4[s]$. We transfer them in three directions: to iterates of
$g\mapsto g'^2-gg''$ by the Desnanot--Jacobi identity, to the Taylor
coefficients of $\Xi$ by a moment integral, and to integral
inequalities for $\Xi$ by Fourier inversion.

\subsection{A differential hierarchy}\label{sec:differential}

The fourth-order condition has a differential consequence for $s$
itself. Write $W_0[s]=1$ and $\tau_m=\eps_mW_m[s]$. The
Desnanot--Jacobi identity for consecutive derivative determinants gives
\begin{equation}\label{eq:Toda}
 W_mW_m''-(W_m')^2=W_{m-1}W_{m+1}.
\end{equation}
Indeed, differentiating $W_m$ leaves only the term in which its last
row is differentiated; all earlier terms have equal adjacent rows.
Differentiating this last-row determinant by columns gives $W_m''$.
Apply Desnanot--Jacobi to the $(m+1)\times(m+1)$ derivative matrix,
deleting its last two rows and columns. The four border minors are
$W_m,W_m',W_m',W_m''$, and the central minor is $W_{m-1}$.
Since $\eps_{m-1}\eps_{m+1}=-1$, wherever the $\tau_j$ are positive,
\begin{equation}\label{eq:log-Am}
 (\log \tau_m)''=-\frac{\tau_{m-1}\tau_{m+1}}{\tau_m^2}.
\end{equation}

\begin{corr}[Differential concavity hierarchy]\label{cor:differential-hierarchy}
Under Assumption~\ref{assump:interval}, the functions
$s$, $s'^2-ss''=-W_2[s]$, and $-W_3[s]$ are strictly log-concave
on $[0,\infty)$. If $\mathcal L(g)=g'^2-gg''$, then
\begin{equation}\label{eq:differential-iterates}
 \mathcal L(s)=\tau_2>0,\qquad
 \mathcal L^2(s)=s\tau_3>0,\qquad
 \mathcal L^3(s)=\tau_2\bigl(\tau_3^2+s^2\tau_4\bigr)>0.
\end{equation}
In contrast, $(\log W_4[s])''(10^{-2})>0$.
\end{corr}
\begin{proof}
Theorem~\ref{thm:main-full} and \eqref{eq:log-Am} give the three
concavity assertions. Applying $\mathcal L(g)=-g^2(\log g)''$
first to $\tau_2$ and then to $s\tau_3$ gives
\eqref{eq:differential-iterates}. Finally,
$(\log W_4)''=W_3W_5/W_4^2>0$ at the certified witness.
\end{proof}

\subsection{Coefficient inequalities}\label{sec:coeff-consequences}

The numbers $\beta_a$ are moments of $s$, so integrating the kernel
$s(x+y)$ against powers in each variable transfers its minors to the
matrix $(\gamma_{r_i+c_j})$. The transfer applies the continuous
Cauchy--Binet (Andr\'eief) formula twice and handles the power
determinants as Chebyshev systems.

\begin{proof}[Proof of Theorem~\ref{thm:coef-RR4}]
  Since
  \[
    \beta_k=\int_0^\infty \Phi(r)r^{2k}\dd r
    =\frac12\int_0^\infty s(u)u^{k-1/2}\dd u,
  \]
  consider, for increasing nonnegative real sequences $r_i,c_j$, the matrix
  \[
    I_{ij}=\int_0^\infty\int_0^\infty
    x^{r_i-3/4}y^{c_j-3/4}s(x+y)\dd x\dd y.
  \]
  All integrals converge: the exponents at zero exceed $-1$, and
  $s$ decays faster than any power at infinity. Applying the
  continuous Cauchy--Binet formula twice gives
  \[
   \det I=\int_{x_1<\cdots<x_m}\int_{y_1<\cdots<y_m}
     \det[x_j^{r_i-3/4}]\det[s(x_i+y_j)]
     \det[y_i^{c_j-3/4}]\dd\boldsymbol y\dd\boldsymbol x,
  \]
  with all variables positive. The power determinants are positive:
  their initial Wronskians have the sign of the Vandermonde in the
  increasing exponents, so the evaluation criterion applies.
  By Theorem~\ref{thm:main-full}, the middle determinant has sign
  $\eps_m$ for $m\le4$.
  Hence $\eps_m\det I>0$, with strictness on the whole integration
  domain.
  Changing variables $w=x+y$, $v=x/(x+y)$, gives
  \[
    I_{ij}=B\left(r_i+\frac14,c_j+\frac14\right)
    \int_0^\infty s(w)w^{r_i+c_j-1/2}\dd w
    =2B\left(r_i+\frac14,c_j+\frac14\right)\beta_{r_i+c_j}.
  \]
  Using
  \[
    \gamma_a=\frac{\sqrt\pi}{4^a\Gamma(a+1/2)}\beta_a,
  \]
  we may write
  \[
    I_{ij}=\frac2{\sqrt\pi}
       \bigl[4^{r_i}\Gamma(r_i+1/4)\bigr]
       \bigl[4^{c_j}\Gamma(c_j+1/4)\bigr]\gamma_{r_i+c_j}.
  \]
  All displayed row and column factors are positive. Hence $\det(I_{ij})$ and $\det(\gamma_{r_i+c_j})$ have the same sign, which proves \eqref{eq:gamma-RR4}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:triple-turan}]
  Let
  \[
    \Delta_m(n)=\det(\gamma_{n+i+j})_{i,j=0}^{m-1}.
  \]
  Theorem~\ref{thm:coef-RR4} gives $\Delta_2(n)<0$, $\Delta_3(n)<0$, and $\Delta_4(n)>0$. Since
  \[
    \Delta_2(n)=\gamma_n\gamma_{n+2}-\gamma_{n+1}^2=-T_{n+1},
  \]
  we get $T_k>0$. Desnanot--Jacobi condensation gives
  \[
    \Delta_3(n)\gamma_{n+2}=\Delta_2(n)\Delta_2(n+2)-\Delta_2(n+1)^2
    =-E_{n+2}.
  \]
  Since $\Delta_3(n)<0$ and $\gamma_{n+2}>0$, the identity gives $E_k>0$. A second condensation identity gives
  \[
    \Delta_4(n)\Delta_2(n+2)=\Delta_3(n)\Delta_3(n+2)-\Delta_3(n+1)^2.
  \]
  Because $\Delta_4(n)>0$ and $\Delta_2(n+2)<0$, the sequence $D_n=-\Delta_3(n)>0$ is strictly log-concave:
  \[
    D_{n+1}^2>D_nD_{n+2}.
  \]
  Since $E_{n+2}=\gamma_{n+2}D_n$, the same identities give the
  more explicit factorization
  \begin{equation}\label{eq:Q-factorization}
   Q_k=T_k\bigl(D_{k-2}^2+
          \gamma_{k-1}\gamma_{k+1}\Delta_4(k-3)\bigr)>0,
   \qquad k\ge3.
  \end{equation}
\end{proof}

\subsection{Fourier-side inequalities}\label{sec:Fourier-side}

Fourier inversion writes each derivative of $s$ as an integral of
$\Xi_\Phi$ against an explicit kernel, so each Wronskian sign becomes a
multilinear integral inequality for $\Xi_\Phi$.
The theta kernel and all its derivatives decay rapidly on the real
line, so $\Phi$ and $\Xi_\Phi$ are Schwartz functions. For fixed $r>0$,
each $\Theta_j(r,\lambda)$ has at most polynomial growth in $\lambda$.
Thus differentiation under the Fourier integral and the applications
of Fubini below are justified by absolute convergence.
Fourier inversion gives
\[
  s(t)=\Phi(\sqrt t)
  =\frac1\pi\int_0^\infty \Xi_\Phi(\lambda)\cos(\lambda\sqrt t)\dd\lambda.
\]
Writing $r=\sqrt t$, we have
\[
  s^{(j)}(t)=\frac1\pi\int_0^\infty \Xi_\Phi(\lambda)\Theta_j(r,\lambda)\dd\lambda,
\]
where $\Theta_j$ is defined by \eqref{eq:Theta-def}. Multilinearity of the determinant in its columns gives
\[
  W_m[s](r^2)=\frac1{\pi^m}
  \int_{(0,\infty)^m}
  \left(\prod_{\ell=1}^m\Xi_\Phi(\lambda_\ell)\right)
  \det(\Theta_{i+j-2}(r,\lambda_j))_{i,j=1}^m
  \dd\lambda_1\cdots\dd\lambda_m.
\]
Multiplying by $\eps_m$ and using Theorem~\ref{thm:main-full} gives \eqref{eq:Fourier-ineq} for $m\le4$. The failure for $m=5$ follows from \eqref{eq:W5-fail}, completing the proof of Theorem~\ref{thm:Fourier-side}.

The first four kernels are
\[
  \Theta_0(r,\lambda)=\cos(r\lambda),
\]
\[
  \Theta_1(r,\lambda)=-\frac{\lambda}{2r}\sin(r\lambda),
\]
\[
  \Theta_2(r,\lambda)=\frac{\lambda}{4r^3}\sin(r\lambda)-\frac{\lambda^2}{4r^2}\cos(r\lambda),
\]
\[
  \Theta_3(r,\lambda)=\frac{r^2\lambda^3\sin(r\lambda)+3r\lambda^2\cos(r\lambda)-3\lambda\sin(r\lambda)}{8r^5}.
\]
For $m=2$, the inequality is the quadratic integral constraint
\[
  \int_0^\infty\int_0^\infty
  \Xi_\Phi(\lambda)\Xi_\Phi(\mu)\Kc_2(r;\lambda,\mu)
  \dd\lambda\dd\mu>0,
\]
where symmetrizing in $\lambda,\mu$ gives
\begin{align*}
  \Kc_2(r;\lambda,\mu)=&
  \frac{\lambda\mu}{4r^2}\sin(r\lambda)\sin(r\mu)
  +\frac{\lambda^2+\mu^2}{8r^2}\cos(r\lambda)\cos(r\mu)\\
  &-\frac{\lambda\sin(r\lambda)\cos(r\mu)+\mu\cos(r\lambda)\sin(r\mu)}{8r^3}.
\end{align*}
The $m=3$ and $m=4$ cases are the corresponding cubic and quartic determinant inequalities.

\begin{aiusage}  %
The results in this paper were developed with an AI assistant (OpenAI's
GPT~Pro). None of the claims were obtained zero-shot: they emerged through
sustained back-and-forth discussion, including failed attempts,
counterexamples, audits, and repairs.
\end{aiusage}

\aiacknowledgements

\end{document}